\documentclass[reqno, 12pt]{amsart}
\usepackage{amsmath}
\usepackage{enumerate}
\usepackage{xcolor}
\usepackage{amsmath, amsthm, amssymb, esint}
\usepackage{amsfonts}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{hyperref}

\hypersetup{
  pdftitle={A frequency gap at the top stratum of the no-sign obstacle problem},
  pdfauthor={Jiangwen Wang and Yunwen Yin}
}

\def\R{\mathbb{R}}
\def\eps{\varepsilon}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\dd}{\,\mathrm{d}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator*{\osc}{osc}
\newcommand{\topset}{\Sigma_{n-1}}
\newcommand{\anom}{\Sigma_{n-1,a}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\laa}{\lambda_{*,a}}
\newcommand{\Hdim}{\dim_{\cH}}
\newcommand{\Hcon}{\cH^s_\infty}
\newcommand{\Cl}{C^{1,\alpha_0}}
\newcommand{\conjpartref}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{conj}[thm]{Conjecture}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem*{rem*}{Remark}

\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother

\title[A frequency gap for the no-sign obstacle problem]
{A frequency gap and the structure of the top stratum in the no-sign obstacle problem}

\author{Jiangwen Wang}
\address{School of Mathematics, Southeast University, Nanjing 211189, P.R. China}
\email{jiangwen\_wang@seu.edu.cn}

\author{Yunwen Yin}
\address{School of Mathematics, Southeast University, Nanjing 211189, P.R. China}
\email{yunwenyin@seu.edu.cn}

\thanks{These authors contributed equally and are listed in alphabetical order}

\begin{document}

\begin{abstract}
In this paper, we study the highest stratum of the singular set in the no-sign obstacle problem. At every point of this stratum, we prove that the limiting frequency of the difference between the solution and its quadratic blow-up is bounded below by $2+\alpha_0$, where $\alpha_0>0$ depends only on the dimension. The key observation is that the normalized difference is uniformly small on the rescaled coincidence set. A modification of its harmonic quadratic projection converts this estimate into a frequency gap. As consequences, we obtain a local $C^{1,\alpha_0}$ covering of the top stratum and the dimension bound for the anomalous set conjectured by Jeon and Shahgholian [Remarks on the fine structure of the free boundary (the no-sign obstacle problem), \emph{Interfaces Free Bound.}(2026), published online]. In dimension two, this covering is of class $C^{1,\frac{1}{2}}$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
In this paper, we consider a solution $u$ of the no-sign obstacle problem
\begin{equation}\label{eq:problem}
 \Delta u=\chi_{\Omega(u)}\quad\text{in } B_1,\qquad
 \Omega(u)=B_1\setminus\Lambda(u),\qquad
 \Lambda(u)=\{u=|\nabla u|=0\},
\end{equation}
where $B_1\subset\R^n$, $n\geq2$, is the unit ball. The set
$\Lambda(u)$ is called the \emph{coincidence set}, and
$\Gamma(u)=\partial\Omega(u)\cap B_1$ is the free boundary.
The equation is understood in the sense of distributions, without
imposing any sign condition on $u$. Interior regularity gives
$u\in W^{2,p}_{\loc}(B_1)$ for every $1<p<\infty$; in particular,
$u$ has a $C^1$ representative, which is the one we use throughout.

\vspace{2mm}

For the classical obstacle problem, the analysis of singular free
boundary points was initiated by Caffarelli and Rivi\`ere~\cite{CR}
in the plane and extended to higher dimensions by Caffarelli~\cite{C77,
C98}. The monotonicity formulas of Weiss~\cite{W} and Monneau~\cite{M}
provide fundamental tools for analyzing quadratic blow-ups at such
points. Building on an epiperimetric inequality, Colombo, Spolaor and
Velichkov~\cite{CSV} obtained a logarithmic convergence rate. The finer
asymptotic behavior of solutions was subsequently investigated by
Figalli and Serra~\cite{FS}, who introduced the distinction between
generic and anomalous points within each stratum of the singular set.
This distinction is also central to the generic regularity theory of
Figalli, Ros-Oton and Serra~\cite{FRS}. For the fully nonlinear obstacle
problem, we refer to Savin and Yu~\cite{SY1, SY2}.

\vspace{2mm}

The no-sign obstacle problem~\eqref{eq:problem} arises in inverse
source problems in potential theory and geophysics~\cite{PSU}.
Since no sign condition is imposed on $u$, the problem is nonvariational
and cannot be treated by minimizing the usual obstacle functional.
The optimal regularity of solutions was established by Andersson,
Lindgren and Shahgholian~\cite{ALS}. The regularity of the free boundary
and the structure of the singular set were investigated by Caffarelli,
Karp and Shahgholian~\cite{CKS} and by Caffarelli and Shahgholian~\cite{CS},
respectively. In two dimensions, Sakai~\cite{Sakai1, Sakai2} developed
an approach based on Schwarz functions. For a comprehensive account
of obstacle-type problems, see~\cite{PSU}.

\vspace{2mm}

This raises the question of whether the singular-set structure
established in~\cite{FS} persists when the solution is allowed to
change sign. In this paper, we investigate the \emph{top stratum}
$\topset$, consisting of the singular points at which the quadratic
blow-up has rank one, and its anomalous subset $\anom$; the precise
definitions are given in Section~\ref{subsec:notation}. Under the
additional assumption of a uniform frequency gap at every point of
$\topset$, Jeon and Shahgholian established the following structural
properties~\cite[Theorem~3.1]{JS} and conjectured that this assumption
is unnecessary.

\begin{conj}[Jeon--Shahgholian {\cite[Conjecture~4.1]{JS}}]\label{conj:JS}
Let $u$ solve~\eqref{eq:problem} in $B_1$.
\begin{enumerate}[(a)]
\item\label{conj:JS:a} If $n=2$, then $\Sigma_1$ is locally contained in a
$C^{1,\frac{1}{2}}$ curve.
\item\label{conj:JS:b} If $n=3$, then $\Sigma_{2,a}$ is discrete. If $n\geq4$, then
$\Hdim(\anom)\leq n-3$.
\item\label{conj:JS:c} If $n\geq3$, then $\topset$ is locally contained in an
$(n-1)$-dimensional manifold of class $\Cl$ for some
$\alpha_0=\alpha_0(n)\in(0,1)$.
\end{enumerate}
\end{conj}

In this article, we prove Conjecture~\ref{conj:JS}. The principal
difficulty is to establish a frequency gap for the second blow-up.
At a point of $\topset$, the first blow-up is nonnegative, even when
the solution changes sign in every neighborhood of that point. Although
the Laplacian of the second blow-up is a nonpositive measure supported
on a hyperplane, its trace on this hyperplane need not have a prescribed
sign. This missing sign information prevents a direct application of
the frequency-gap argument for the classical obstacle problem
\cite[Remark~2.6]{JS}.

\vspace{2mm}

A related frequency gap occurs in the thin obstacle problem with weight
$|y|^a$, where $-1<a<0$. On the highest stratum, Fern\'andez-Real and
Jhaveri~\cite{FJ} proved that the second blow-up has strictly greater
homogeneity than the first, using its nonnegativity on the spine of
the first blow-up. Such sign information is likewise unavailable in
the present setting. We overcome this obstacle by estimating the
normalized remainder on the coincidence set before passing to the limit.

\subsection{Notation}\label{subsec:notation}
We begin by fixing some basic notation. For $a\in\R^n$ and $r>0$,
$B_r(a)$ denotes the open ball of radius $r$ centered at $a$, and
$B_r=B_r(0)$.

A free boundary point $a\in\Gamma(u)$ is called \emph{singular} if
there exists a sequence of positive radii $r_j\to0$ such that the
rescalings
\[
 u_{a,r_j}(x)=\frac{u(a+r_jx)}{r_j^2}
\]
converge in $C^1_{\loc}(\R^n)$ to a homogeneous quadratic polynomial
$p_{*,a}$ satisfying $\Delta p_{*,a}=1$. The set of all singular points
is denoted by $\Sigma$. Chen, Feng and Li~\cite{CFL} proved that the
blow-up $p_{*,a}$ is independent of the sequence of radii; see
also~\cite{CFLW} for the related superconductivity problem.

\vspace{1mm}

The kernel of the Hessian determines the stratification of $\Sigma$.
For each $a\in\Sigma$, set $L_a=\ker D^2p_{*,a}$ and define
\[
 \Sigma_m=\{a\in\Sigma:\dim L_a=m\},\qquad m=0,\ldots,n-1.
\]
If $a$ belongs to the top stratum $\topset$, then the symmetric matrix
$D^2p_{*,a}$ has rank one and trace one. Consequently, there exists
a unit vector $\nu_a$ such that
\begin{equation}\label{eq:rankone}
 p_{*,a}(x)=\frac{1}{2}(x\cdot\nu_a)^2,\qquad L_a=\nu_a^\perp.
\end{equation}
On this stratum, the uniqueness of the blow-up also follows directly
from~\eqref{eq:small} in Lemma~\ref{lem:freq}.

\vspace{1mm}

We next introduce the frequency function. Let $U\subset\R^n$ be open,
and let $v\in H^1_{\loc}(U)\cap C^0(U)$. For every ball satisfying
$\overline{B_r(z)}\subset U$, Almgren's frequency of $v$ at $z$ is
given by
\begin{equation}\label{eq:freqdef}
 \Phi(r,v,z)=\frac{r\int_{B_r(z)}|\nabla v|^2\dd x}
                    {\int_{\partial B_r(z)}v^2\dd\sigma},
\end{equation}
provided that the denominator is positive. When $z=0$, we abbreviate
this as $\Phi(r,v)$.

\vspace{1mm}

To define the limiting frequency at a singular point, we consider the
remainder
\[
 w_a(x)=u(a+x)-p_{*,a}(x),\qquad x\in B_1-a,\qquad a\in\topset.
\]
If $w_a\not\equiv0$, Lemma~\ref{lem:freq} (see Section \ref{sec:compact} below) ensures that the limit
\[
 \laa=\Phi(0+,w_a):=\lim_{r\to0^+}\Phi(r,w_a)
\]
exists. The degenerate case $w_a\equiv0$ requires no further analysis:
the highest stratum then lies in the hyperplane $a+L_a$. Accordingly, we
set $\laa=+\infty$ in this case and exclude it from the proofs below.

\vspace{1mm}

Finally, following~\cite{JS}, we use the limiting frequency to divide
$\topset$ into its \emph{anomalous} and \emph{generic} subsets:
\[
 \anom=\{a\in\topset:\laa<\frac{5}{2}\},\qquad
 \Sigma_{n-1,g}=\topset\setminus\anom.
\]

\subsection{Main results}
Our first main result establishes the frequency gap conjectured by
Jeon and Shahgholian~\cite[Section~4]{JS}. The gap is uniform over
the entire top stratum and depends only on the dimension.

\begin{thm}\label{thm:gap}
Let $u$ be a solution of~\eqref{eq:problem}. There exists a constant
$\alpha_0=\alpha_0(n)\in(0,\frac{1}{2})$ such that
\begin{equation}\label{eq:gap}
 \laa\geq 2+\alpha_0\qquad\text{for every }a\in\topset .
\end{equation}
\end{thm}

Combined with the results of Jeon and Shahgholian, this frequency gap
resolves Conjecture~\ref{conj:JS}. It also yields sharper information
in dimensions two and three.

\begin{thm}\label{thm:structure}
Let $u$ solve~\eqref{eq:problem} in $B_1$. Then all three assertions
of Conjecture~\ref{conj:JS} hold, with $\alpha_0$ in~\conjpartref{conj:JS:c}
given by Theorem~\ref{thm:gap}. Moreover, in dimension two,
$\laa\geq\frac{5}{2}$ for every $a\in\Sigma_1$; in dimension three,
every point of $\Sigma_{2,a}$ is isolated in $\Sigma_2$.
\end{thm}

\vspace{2mm}

\subsection{Idea of the proof}
After a translation and a rotation, we may assume that $0\in\topset$
and $p_*(x)=\frac{x_n^2}{2}$. If $\lambda_{*,0}-2$ is sufficiently
small, then $\Phi(2r,w_0)$ remains close to two at all sufficiently
small scales. We argue by contradiction that this cannot happen.
The argument proceeds in four steps.

\smallskip
\noindent\textbf{Step 1.} \emph{Control the remainder on the coincidence set.}
We normalize $w_0(r\,\cdot)$ to obtain a function $v_r$ with unit
$L^2(\partial B_1)$ norm. Since the tangential derivatives of
$w_0=u-p_*$ agree with those of $u$, they vanish on $\Lambda(u)$ and
are harmonic outside this set. Combined with the energy bounds, this
yields local uniform convergence along subsequences. Using in addition
that $\partial_n u=0$ on $\Lambda(u)$, we prove that, for each compact
set $K\subset\R^n$, both $|x_n|$ and $|v_r(x)|$ tend to zero uniformly
for $x\in K\cap r^{-1}\Lambda(u)$.

\smallskip
\noindent\textbf{Step 2.} \emph{Localize the projection identity.}
Let $M(r)$ denote the $L^2(\partial B_1)$ projection of
$\frac{w_0(r\,\cdot)}{r^2}$ onto the space of homogeneous harmonic
quadratic polynomials. The derivative $M'(r)$ contains an integral
over $\Lambda(u)\cap B_r$. To retain only the contribution from the
boundary sphere $\Lambda(u)\cap\partial B_r$, we introduce the modified
moment
\[
 J(r)=M(r)+\frac{rM'(r)}{n+2}.
\]
Upon differentiation, the volume contributions cancel. Consequently,
for almost every $r$, the derivative $J'(r)$ receives contributions
only from directions $\theta\in\partial B_1$ satisfying
$r\theta\in\Lambda(u)$.

\smallskip
\noindent\textbf{Step 3.} \emph{Transfer the estimate to the modified moment.}
We next show that $J(r)$ inherits the smallness established in Step~1.
Consider the sequence of normalized remainders $v_j$ appearing in the
compactness argument of Lemma~\ref{lem:onescale}. As the frequency
tends to two, the Weiss identity forces any limit to be homogeneous
of degree two, and Lemma~\ref{lem:degree2} shows that it is harmonic.
The projection therefore preserves the limit, while the masses of
the nonnegative measures $-\Delta v_j$ on $\overline B_1$ tend to zero.
By~\eqref{eq:ballmoment}, the normalized correction term consequently
tends to zero. Hence, at every sufficiently small scale, $J(r)\ne0$,
and $\frac{J(r)}{\|J(r)\|_{L^2(\partial B_1)}}$ is uniformly close
to $v_r$ on $\partial B_1$. It follows from Step~1 that this normalized
polynomial is small in every direction contributing to $J'(r)$.

\smallskip
\noindent\textbf{Step 4.} \emph{Compare the norm of $J$ with a fixed component.}
By Step~1, the contributing directions lie close to the equator, where
$Y(x)=x_n^2-\frac{|x|^2}{n}$ is uniformly negative. Let
$\widehat Y=\frac{Y}{\|Y\|_{L^2(\partial B_1)}}$. Testing the identity
for $J'(r)$ first against the normalized moment and then against
$\widehat Y$ yields, for almost every sufficiently small $r$,
\[
 \left|\frac{\dd}{\dd r}\|J(r)\|_{L^2(\partial B_1)}\right|
 \leq\frac{1}{2}\frac{\dd}{\dd r}
 \langle J(r),\widehat Y\rangle_{L^2(\partial B_1)}.
\]
The factor $\frac{1}{2}$ is obtained by choosing $\lambda_{*,0}-2$
sufficiently small, depending only on $n$. Since $J(0+)=0$, integrating
this inequality and applying the Cauchy--Schwarz inequality give
\[
 0<\|J(r)\|_{L^2(\partial B_1)}
 \leq\frac{1}{2}\langle J(r),\widehat Y\rangle_{L^2(\partial B_1)}
 \leq\frac{1}{2}\|J(r)\|_{L^2(\partial B_1)},
\]
which is impossible.

\vspace{2mm}

\subsection{Main contributions}
The proof rests on two main ingredients.

\begin{enumerate}[(1)]
\item \textit{Quantitative decay on the coincidence set.}
Using the normalization
$\frac{u(rx)}{r^2}=p_*(x)+\eps(r)v_r(x)$ from~\eqref{eq:rescale},
Lemma~\ref{lem:contact} establishes, for every compact set
$K\subset\R^n$, the uniform estimates
\[
 |x_n|\leq C_K\eps(r)^{\frac{n+1}{2n+1}},\qquad
 |v_r(x)|\leq C_K\eps(r)^{\frac{1}{2n+1}}
\]
for all sufficiently small $r$ and all
$x\in K\cap r^{-1}\Lambda(u)$. The crucial point is the strict
improvement over the exponent $\frac{1}{2}$ in the first estimate.
Indeed, on the rescaled coincidence set,
$|v_r(x)|=\frac{x_n^2}{2\eps(r)}$, so the exponent $\frac{1}{2}$ would
yield only boundedness of $v_r$. Since
$\frac{n+1}{2n+1}>\frac{1}{2}$, our estimate instead gives uniform
decay, even along coincidence points that vary with the scale $r$.

\vspace{1mm}

\item \textit{A new application of modified harmonic quadratic moments.}
Modified projections were introduced by Chen, Feng, Li and
Wang~\cite{CFLW} to establish uniqueness of blow-ups in the
superconductivity problem. Here we use the corresponding modified
moment $J(r)$ for a different purpose: combining its localized
derivative identity with the decay estimate in~\textup{(1)}, we obtain
a uniform frequency gap. This argument does not require any sign
condition on the trace of the second blow-up.
\end{enumerate}

\vspace{1mm}

\noindent  {\bf Organization of the article.}
The paper is organized as follows. Section~\ref{sec:compact} develops
the compactness theory for normalized remainders and establishes their
quantitative decay on the coincidence set. In Section~\ref{sec:gap},
these estimates are combined with the modified harmonic quadratic
moment to prove the frequency gap in Theorem~\ref{thm:gap}.
Section~\ref{sec:limits} concerns second blow-ups: we derive a domain
variation identity and analyze the evolution of their symmetries under
further rescaling. Finally, Section~\ref{sec:geometry} combines
dimension reduction with Whitney's extension theorem to establish the
geometric conclusions of Theorem~\ref{thm:structure}.

\vspace{1mm}

\subsection*{Use of AI}
A key idea in the proof of the frequency gap originated from
interactions with AI. Specifically, AI suggested comparing the
rate of change of the norm of the modified moment $J(r)$ with
that of its component in a fixed direction. GPT 6.3 Astra (OpenAI)
and Qwen APP (Alibaba) were also used to refine the arguments
and simplify the proofs through repeated interactions.
The final version of the manuscript was written from scratch
by the authors, with AI assistance in improving the exposition
and correcting errors and typographical mistakes.

\vspace{3mm}

\section{Frequency and compactness of the normalized remainders}\label{sec:compact}

\subsection{Monotonicity formulas}
By translating and rotating, we may assume that $0\in\topset$ and
$p_*(x)=\frac{1}{2}x_n^2$. Write
\[
 x=(x',t),\qquad L=\{t=0\},\qquad w=u-p_*,\qquad \Lambda=\Lambda(u).
\]
We consider only balls whose closures lie in the domain of $u$.
Since $w=-\frac{1}{2}t^2$ and $\nabla w=-te_n$ on $\Lambda$,
\eqref{eq:problem} gives, almost everywhere,
\begin{equation}\label{eq:basic}
 \Delta w=-\chi_\Lambda,\qquad
 w\Delta w=p_*\chi_\Lambda\geq0,\qquad
 ((x-z)\cdot\nabla w)\Delta w=2w\Delta w\quad(z\in L).
\end{equation}

Denote the inner product on $L^2(\partial B_1,\dd\sigma)$ by
$\ip{\cdot}{\cdot}$ and set
\begin{equation}\label{eq:energies}
 \begin{aligned}
 H(r)&=\int_{\partial B_1} w(r\theta)^2\dd\sigma(\theta),&
 h(r)&=\sqrt{H(r)},\\
 D(r)&=r^{2-n}\int_{B_r}|\nabla w|^2\dd x,&
 E(r)&=r^{2-n}\int_{B_r}w\Delta w\dd x .
 \end{aligned}
\end{equation}
For convenience, we use a dot over $f$ to denote differentiation
with respect to $\log r$, so that $\dot f(r)=rf'(r)$. We retain the term $E$ in the
monotonicity formulas of~\cite[Lemma~2.1]{JS} and~\cite[Section~2]{FS}
to estimate the growth of $h$ in terms of the frequency.

\begin{lem}\label{lem:freq}
For every admissible $r>0$, we have $H(r)>0$. Set
$N(r)=\frac{D(r)}{H(r)}=\Phi(r,w)$, $e(r)=\frac{E(r)}{H(r)}$
and $g_r(\theta)=r\partial_\nu w(r\theta)$.
Then $N\geq2$ and, for almost every $r$,
\begin{equation}\label{eq:frequency}
 \frac{\dot h}{h}=N+e,\qquad
 \frac{\dot N}{2}
 =\frac{\left\|g_r-Nw(r\,\cdot)\right\|_{L^2(\partial B_1)}^2}{H}+(N-2)e\geq e^2.
\end{equation}
In particular, $\lambda_*=\Phi(0+,w)$ exists and
$\frac{h(r)}{r^\gamma}$ is nondecreasing for every $\gamma\leq\lambda_*$.
Moreover,
\begin{equation}\label{eq:small}
 \eps(r):=\frac{h(r)}{r^2}\longrightarrow0\quad\text{as }r\to0.
\end{equation}
For any two admissible radii $0<a<b$,
\begin{equation}\label{eq:height}
 0\leq\log\frac{h(b)}{h(a)}-\int_a^b N(s)\frac{\dd s}{s}
 \leq\left(\frac{N(b)-N(a)}{2}\log\frac{b}{a}\right)^{\frac{1}{2}}.
\end{equation}
\end{lem}

\begin{proof}
By~\eqref{eq:basic}, $\Delta(w^2)=2|\nabla w|^2+2w\Delta w\geq0$.
If $H(r)=0$, the maximum principle gives $w=0$ in $B_r$.
On each side of $L$, the set where $w$ vanishes locally is open
and relatively closed. Indeed, at any limit point off $L$ we have
$u=p_*>0$, so $w$ is harmonic nearby and vanishes there by unique
continuation. Both sides of the translated ball are connected.
Continuity across $L$ would thus give $w\equiv0$, contrary to our
assumption.

Integration by parts and the Rellich identity give
\begin{equation}\label{eq:HD}
 \frac{1}{2}\dot H=\ip{w(r\,\cdot)}{g_r}=D+E,\qquad
 \dot D=2\|g_r\|_{L^2(\partial B_1)}^2-4E .
\end{equation}
Indeed, by~\eqref{eq:basic},
\[
 \dvg\big(|\nabla w|^2x-2(x\cdot\nabla w)\nabla w\big)
 =(n-2)|\nabla w|^2-4w\Delta w .
\]
Integrating over $B_r$ gives the formula for $\dot D$.
The regularity $w\in W^{2,2}_{\loc}$ justifies this computation for
almost every $r$. All quantities in~\eqref{eq:energies} are locally
absolutely continuous for $r>0$.

Combining the identities in~\eqref{eq:HD} gives the Weiss formula
\[
 r\frac{\dd}{\dd r}\left(\frac{D(r)-2H(r)}{r^4}\right)
 =\frac{2}{r^4}\left\|g_r-2w(r\,\cdot)\right\|_{L^2(\partial B_1)}^2 .
\]
Along the sequence defining the first blow-up,
$\frac{w(r\,\cdot)}{r^2}\to0$ in $C^1(\overline B_1)$.
Thus $\frac{D(r)-2H(r)}{r^4}$ tends to zero along this sequence.
Monotonicity gives $D\geq2H$, hence $N\geq2$.

By~\eqref{eq:HD}, $\frac{\dot h}{h}=N+e$ and
\[
 \frac{\dot N}{2}=\frac{\|g_r\|_{L^2(\partial B_1)}^2}{H}-2e-N(N+e).
\]
Completing the square gives the formula for $\dot N$
in~\eqref{eq:frequency}. The lower bound follows from $N\geq2$,
$e\geq0$ and Cauchy--Schwarz applied to
$\ip{g_r-Nw(r\,\cdot)}{w(r\,\cdot)}=E$.

Thus $N$ has a limit $\lambda_*\geq2$ at zero. Since
$\frac{\dot h}{h}\geq\lambda_*$, the ratio $\frac{h(r)}{r^\gamma}$
is nondecreasing for $\gamma\leq\lambda_*$. Taking $\gamma=2$ and
using the same blow-up sequence gives~\eqref{eq:small}. Finally,
\eqref{eq:height} follows by integrating $\frac{\dot h}{h}-N=e$
and applying Cauchy--Schwarz with $e^2\leq\frac{\dot N}{2}$.
\end{proof}

\vspace{1mm}

\subsection{Tangential derivatives and the coincidence set}
The following estimate applies both to normalized remainders and
to further rescalings of their limits.

\begin{lem}\label{lem:anisotropic}
Let $v\in H^1(B_{2R})\cap C^0(B_{2R})$. If $|\partial_\tau v|$
is distributionally subharmonic for every unit vector $\tau\in L$,
then, with $\eta=\frac{1}{n+1}$,
\begin{equation}\label{eq:holder}
 \|\nabla_{x'}v\|_{L^\infty(B_R)}
  +\|v\|_{C^{0,\eta}(B_R)}
 \leq C(n,R)\|v\|_{H^1(B_{2R})}.
\end{equation}
\end{lem}

\begin{proof}
By scaling, we may assume that $R=1$ and $\|v\|_{H^1(B_2)}\leq1$.
Applying the mean value inequality to mollifications of
$|\partial_\tau v|$ and passing to the limit at Lebesgue points gives
$\|\nabla_{x'}v\|_{L^\infty(B_{\frac{3}{2}})}\leq C(n)$.
By slicing, $v$ is uniformly Lipschitz on almost every horizontal
slice of $B_{\frac{3}{2}}$, hence on every slice by continuity.

To estimate the variation in the normal direction, fix
$(x',s),(x',t)\in B_1$ with $s<t$. For $0<\rho<\frac{1}{4}$,
let $A_\rho(z)$ be the average of $v(\cdot,z)$ over the disk
$B'_\rho(x')\subset\R^{n-1}$. Integrating the normal derivative
and applying Cauchy--Schwarz, we obtain
\[
 |A_\rho(t)-A_\rho(s)|
 \leq |B'_\rho|^{-\frac{1}{2}}(t-s)^{\frac{1}{2}}
 \|\partial_n v\|_{L^2(B'_\rho(x')\times(s,t))}.
\]
The tangential Lipschitz bound at the two endpoints then gives
\[
 |v(x',t)-v(x',s)|
 \leq C\rho+C\rho^{-\frac{n-1}{2}}(t-s)^{\frac{1}{2}}.
\]
Taking $\rho=\frac{1}{8}(t-s)^\eta$ gives the desired exponent.
Join any two points in $B_1$ by a horizontal and a vertical segment.
Placing the horizontal segment at the height closer to zero keeps
both segments in $B_1$.
The two estimates control the H\"older seminorm, and the $L^2$ bound
controls the mean.
\end{proof}

Following~\cite{JS}, we set
\begin{equation}\label{eq:rescale}
 U_r(x)=\frac{u(rx)}{r^2}=p_*(x)+\eps(r)v_r(x),\qquad
 v_r(x)=\frac{w(rx)}{h(r)},\qquad K_r=r^{-1}\Lambda .
\end{equation}
Then $\|v_r\|_{L^2(\partial B_1)}=1$. We call any locally uniform
limit of $v_{r_j}$ along a sequence $r_j\to0$ a \emph{second blow-up}
of $u$ at the origin.

For $\tau\in L$, the function
$\partial_\tau v_r=\frac{\partial_\tau U_r}{\eps(r)}$ is continuous,
vanishes on $K_r$ and is harmonic off $K_r$. Its absolute value
is subharmonic, since the mean value inequality holds automatically
at its zeros.

\begin{lem}\label{lem:contact}
Suppose $B_{2R}(y)$ lies in the domain of $U_r$ and
$\|v_r\|_{H^1(B_{2R}(y))}\leq A$. If $\eps=\eps(r)$ is sufficiently
small depending only on $n$ and $R$, then
\begin{equation}\label{eq:contact}
 |x_n|\leq C\eps^{\frac{n+1}{2n+1}},\qquad
 |v_r(x)|\leq C\eps^{\frac{1}{2n+1}}
 \quad\text{for every }x\in K_r\cap B_R(y),
\end{equation}
where $C=C(n,R,A)$ and $|x_n|$ is the distance to the fixed plane $L$.
\end{lem}

\begin{proof}
Applying Lemma~\ref{lem:anisotropic} on interior balls gives a uniform
$C^{0,\eta}$ bound for $v_r$ on $B_{\frac{3R}{2}}(y)$. Set
$W=U_r-p_*=\eps v_r$. For $x\in B_R(y)$ and $0<d<\frac{R}{2}$,
define $V(z)=W(x+dz)-W(x)$ on $B_1$. Since $\Delta W=-\chi_{K_r}$,
we have $\|\Delta V\|_{L^\infty(B_1)}\leq d^2$. Applying the interior
gradient estimate for Poisson's equation~\cite[Proposition~2.18]{FRRO}
to $V$ and using $\nabla V(0)=d\nabla W(x)$, we obtain
\begin{equation}\label{eq:grad}
 |\nabla W(x)|\leq C_n\left(\frac{\osc_{B_d(x)}W}{d}+d\right)
 \leq C\left(\eps d^{\eta-1}+d\right).
\end{equation}
The first inequality also follows by applying the interior $W^{2,p}$
estimate \cite[Theorem~9.11]{GT} to $V$ with $p=2n$ and using the Sobolev embedding~\cite[Theorem 7.26(ii)]{GT} on $B_{\frac{1}{2}}$.

Choosing $d=\eps^{\frac{1}{2-\eta}}$ balances the two terms.
On $K_r$ we have $\nabla W=-x_ne_n$ and $W=-\frac{x_n^2}{2}$.
Thus, for $x\in K_r\cap B_R(y)$,
\[
 |x_n|\leq C\eps^{\frac{1}{2-\eta}},\qquad
 |v_r(x)|=\frac{x_n^2}{2\eps}\leq C\eps^{\frac{\eta}{2-\eta}}.
\]
Substituting $\eta=\frac{1}{n+1}$ proves~\eqref{eq:contact}.
\end{proof}

\begin{rem}
On $K_r\cap B_R(y)$, boundedness of $v_r$ alone gives
$|x_n|=O(\sqrt{\eps})$. The improvement to $o(\sqrt{\eps})$
in~\eqref{eq:contact} forces $v_r$ to vanish in the limit even
along moving coincidence points.
\end{rem}

\subsection{Limits of normalized remainders}
To pass from weak to strong $H^1$ convergence, we use the following
energy identity. Let $G$ be open and $f\in H^1_{\loc}(G)\cap C^0(G)$.
If $\Delta f$ is a locally finite signed measure, then
\begin{equation}\label{eq:measure}
 \int_G \phi|\nabla f|^2\dd x
 =\frac{1}{2}\int_G f^2\Delta\phi\dd x
   -\int_G\phi f\dd(\Delta f),\qquad \phi\in C_c^\infty(G).
\end{equation}
This follows by testing $\Delta f$ against $\phi f$, which we may
approximate uniformly and in $H^1$ by smooth functions supported in
a fixed compact subset of $G$.

We now combine this identity with the preceding estimates to establish
compactness of the normalized remainders.

\begin{prop}\label{prop:compact}
Let $1<R_0\leq\infty$, with $B_\infty=\R^n$. Let $(u_j)$ be a sequence
of solutions, each translated and rotated so that the origin lies
in the top stratum and the first blow-up is $p_*(x)=\frac{1}{2}x_n^2$.
Write $w_j=u_j-p_*$ and define $h_j,N_j,\eps_j$ as in
Lemma~\ref{lem:freq}. Given scales $r_j>0$, set
\[
 b_j=\eps_j(r_j),\qquad v_j(x)=\frac{w_j(r_jx)}{h_j(r_j)},\qquad
 K_j=r_j^{-1}\Lambda(u_j).
\]
Assume that the rescaled domains eventually contain every compact
subset of $B_{R_0}$ and that
\begin{equation}\label{eq:convassump}
 b_j\longrightarrow0,\qquad
 N_j(r_jR)\longrightarrow\lambda<\infty
 \quad\text{for each }0<R<R_0 .
\end{equation}
Then a subsequence of $v_j$ converges locally uniformly and strongly
in $H^1_{\loc}(B_{R_0})$ to a $\lambda$-homogeneous function $q$ with
$\|q\|_{L^2(\partial B_1)}=1$. Moreover,
\begin{equation}\label{eq:limitmeasure}
 \mu_j:=-\Delta v_j=\frac{1}{b_j}\chi_{K_j}\dd x
 \ \rightharpoonup\ \mu:=-\Delta q\geq0,\qquad
 \supp\mu\subset L\cap\{q=0\}
\end{equation}
locally as measures. The measures $v_j\mu_j$ converge to zero locally
in total variation, and $|\partial_\tau q|$ is subharmonic for every
$\tau\in L$.
\end{prop}

\begin{proof}
By monotonicity, $N_j(r_js)\to\lambda$ uniformly on compact
subintervals of $(0,R_0)$. Applying~\eqref{eq:height} between
$r_j$ and $r_jR$ thus gives, for each $0<R<R_0$,
\begin{equation}\label{eq:heightlimit}
 \left\|v_j(R\,\cdot)\right\|_{L^2(\partial B_1)}=\frac{h_j(r_jR)}{h_j(r_j)}
 \longrightarrow R^\lambda .
\end{equation}
Monotonicity of $h_j$ and the definition of $N_j$ give, respectively,
\begin{equation}\label{eq:energycontrol}
 \begin{aligned}
 \int_{B_R}v_j^2\dd x
 &\leq\frac{R^n}{n}\left\|v_j(R\,\cdot)\right\|_{L^2(\partial B_1)}^2,\\
 \int_{B_R}|\nabla v_j|^2\dd x
 &=R^{n-2}N_j(r_jR)\left\|v_j(R\,\cdot)\right\|_{L^2(\partial B_1)}^2.
 \end{aligned}
\end{equation}
Thus $v_j$ is locally bounded in $H^1$. Lemma~\ref{lem:anisotropic}
gives local equicontinuity. Passing to a subsequence, we obtain
$v_j\to q$ locally uniformly and weakly in $H^1_{\loc}(B_{R_0})$.
In particular, $\|q\|_{L^2(\partial B_1)}=1$.

To prove homogeneity, fix $0<a<b<R_0$ and integrate~\eqref{eq:frequency}
from $r_ja$ to $r_jb$. After rescaling, we obtain
\begin{equation}\label{eq:homerror}
 \int_a^b
 \frac{\left\|s\partial_s v_j(s\,\cdot)-N_j(r_js)v_j(s\,\cdot)\right\|_{L^2(\partial B_1)}^2}
      {\left\|v_j(s\,\cdot)\right\|_{L^2(\partial B_1)}^2}\frac{\dd s}{s}
 \leq\frac{N_j(r_jb)-N_j(r_ja)}{2}\longrightarrow0.
\end{equation}
The denominators are uniformly bounded above on $[a,b]$.
Since $N_j(r_js)\to\lambda$ uniformly there, polar coordinates give
$x\cdot\nabla v_j-\lambda v_j\to0$ in $L^2(B_b\setminus B_a)$.
Passing to the weak limit yields $x\cdot\nabla q=\lambda q$ on every
such annulus. Integrating along almost every ray and using continuity
gives the homogeneity of $q$.

For strong convergence, fix a compact set $K\subset B_{R_0}$ and
a nonnegative $\phi\in C_c^\infty(B_{R_0})$ equal to one near $K$.
Since $\mu_j(K)\leq\int\phi\dd\mu_j=-\int v_j\Delta\phi\dd x$,
the measures $\mu_j$ are locally bounded. Thus distributional
convergence to $-\Delta q$ implies weak convergence as measures.
By Lemma~\ref{lem:contact}, both $x_n$ and $v_j$ tend uniformly to
zero on $K_j\cap K$. Since $K$ is arbitrary and $v_j\to q$ locally
uniformly, every limit point of $K_j$ in $B_{R_0}$ lies in
$L\cap\{q=0\}$. This proves~\eqref{eq:limitmeasure}. Moreover,
\[
 \int_K |v_j|\dd\mu_j
 \leq C_K b_j^{\frac{1}{2n+1}}\mu_j(K)\longrightarrow0.
\]
Since $q\mu=0$, applying~\eqref{eq:measure} to $v_j$ and $q$ yields
\[
 \lim_{j\to\infty}\int\phi|\nabla v_j|^2\dd x
 =\frac{1}{2}\int q^2\Delta\phi\dd x
 =\int\phi|\nabla q|^2\dd x.
\]
Together with weak convergence, this gives $\nabla v_j\to\nabla q$
in $L^2(K)$. In particular, $|\partial_\tau v_j|\to|\partial_\tau q|$
in $L^2_{\loc}$, so subharmonicity passes to the limit.
\end{proof}

When $\lambda=2$, the limit in Proposition~\ref{prop:compact} is a
harmonic quadratic polynomial by the following lemma.

\begin{lem}\label{lem:degree2}
Let $1<R_0\leq\infty$ and let $q\in C^0(B_{R_0})$ be homogeneous
of degree two. If $\mu=-\Delta q$ is a nonnegative Radon measure
supported on $L$, then $q$ is a harmonic quadratic polynomial.
\end{lem}

\begin{proof}
The harmonic polynomial
\begin{equation}\label{eq:Y}
 Y(x)=x_n^2-\frac{|x|^2}{n}
\end{equation}
is strictly negative on $L\setminus\{0\}$. For
$\psi\in C_c^\infty((0,R_0))$, the homogeneity of $q$ and $Y$ gives
\begin{align*}
 -\int Y(x)\psi(|x|)\dd\mu
 &=\int q(x)\Delta\big(Y(x)\psi(|x|)\big)\dd x\\
 &=\ip{q}{Y}\int_0^{R_0}
 \frac{\dd}{\dd r}\big(r^{n+3}\psi'(r)\big)\dd r=0 .
\end{align*}
Taking $\psi\geq0$ shows that $\mu$ is supported at the origin.
To exclude an atom there, choose $\phi\in C_c^\infty(B_1)$ equal
to one near zero. By homogeneity,
\[
 \mu(\{0\})=\int\phi\left(\frac{x}{s}\right)\dd\mu(x)
 \leq \frac{C}{s^2}\int_{B_s}|q|\dd x\leq C s^n
 \quad(0<s<1).
\]
Letting $s\to0$ gives $\mu=0$. Thus $q$ is harmonic, and its Taylor
expansion at the origin reduces by homogeneity to its quadratic term.
\end{proof}

\vspace{3mm}

\section{The frequency gap}\label{sec:gap}

\subsection{The modified quadratic moment}
Let $\cQ$ be the space of homogeneous harmonic quadratic polynomials
on $\R^n$, identified with their restrictions to $\partial B_1$.
Denote the orthogonal projection onto $\cQ$ in $L^2(\partial B_1)$
by $\Pi$. In the coordinates of Section~\ref{sec:compact}, set
\begin{equation}\label{eq:moments}
 M(r)=\Pi\left[\frac{w(r\,\cdot)}{r^2}\right],\qquad
 J(r)=M(r)+\frac{\dot M(r)}{n+2}.
\end{equation}
Chen, Feng, Li and Wang~\cite[(3.5)--(3.6)]{CFLW} used this correction
to prove uniqueness of blow-ups for the superconductivity problem.
Its key feature here is that $\dot J(r)$ depends only on
$\Lambda\cap\partial B_r$.

\begin{lem}\label{lem:moments}
On the interval of admissible radii, $M$ is of class $C^1$ and $J$
is locally absolutely continuous. Moreover, $J(0+)=0$ and, for
every $P\in\cQ$,
\begin{align}
 \ip{\dot M(r)}{P}
   &=-\frac{1}{r^{n+2}}\int_{B_r\cap\Lambda}P(x)\dd x,
   \label{eq:ballmoment}\\
 \ip{\dot J(r)}{P}
   &=-\frac{1}{n+2}\int_{\partial B_1}\chi_\Lambda(r\theta)P(\theta)\dd\sigma(\theta).
   \label{eq:shellmoment}
\end{align}
The first identity holds for every $r$ and the second for almost
every $r$, with an exceptional set independent of $P$.
\end{lem}

\begin{proof}
Since $w\in C^1$, we may differentiate under the integral sign.
Green's identity and $\partial_\nu P=\frac{2P}{r}$ on $\partial B_r$
give
\begin{align*}
 \ip{\dot M(r)}{P}
 &=\frac{1}{r^2}\int_{\partial B_1}
        \big(r\partial_\nu w(r\theta)-2w(r\theta)\big)P(\theta)\dd\sigma\\
 &=\frac{1}{r^{n+2}}\int_{\partial B_r}
       (P\partial_\nu w-w\partial_\nu P)\dd\sigma
 =\frac{1}{r^{n+2}}\int_{B_r} P\Delta w\dd x .
\end{align*}
Substituting $\Delta w=-\chi_\Lambda$ gives~\eqref{eq:ballmoment}
first for almost every $r$ and then for every $r$ by continuity.
In polar coordinates, the right-hand side is locally absolutely
continuous in $r$. Hence so are $\dot M$ and $J$. Differentiating
with respect to $\log r$ gives
\[
 \ip{\ddot M(r)+(n+2)\dot M(r)}{P}
       =-\int_{\partial B_1}\chi_\Lambda(r\theta)P(\theta)\dd\sigma .
\]
Dividing by $n+2$ gives~\eqref{eq:shellmoment}. Taking the union of
the exceptional sets for a basis of $\cQ$ gives a common null set.

Finally, $\|M(r)\|_{L^2(\partial B_1)}\leq\eps(r)\to0$
by~\eqref{eq:small}. Since $U_r=0$ on $K_r$ and $\eps$ is nondecreasing,
\[
 \int_{K_r\cap B_1}p_*^2\dd x
 \leq\int_{B_1}|U_r-p_*|^2\dd x
 =\int_0^1 s^{n+3}\eps(rs)^2\dd s
 \leq\frac{\eps(r)^2}{n+4}.
\]
Thus $|K_r\cap B_1\cap\{p_*>\delta\}|\to0$ for every $\delta>0$.
Letting $\delta\to0$ gives $|K_r\cap B_1|\to0$ since $p_*>0$ almost
everywhere. By~\eqref{eq:ballmoment},
$\ip{\dot M(r)}{P}=-\int_{K_r\cap B_1}P\dd x\to0$.
Finite dimensionality gives $\dot M(r)\to0$, hence $J(0+)=0$.
\end{proof}

\subsection{An estimate at a single scale}
We next estimate the normalized moment in the directions contributing
to~\eqref{eq:shellmoment}. For this estimate we may center the balls
at any point, which we take to be the origin. With
$p_*(x)=\frac{1}{2}x_n^2$ and $w=u-p_*$,
\eqref{eq:basic}, \eqref{eq:HD} and~\eqref{eq:ballmoment} still hold.
In particular, $H$ is nondecreasing. The proof of
Lemma~\ref{lem:contact} uses only the equation and~\eqref{eq:rescale},
so it applies whenever $h(r)>0$.

\begin{lem}\label{lem:onescale}
For every $\delta>0$ there exists $\sigma=\sigma(n,\delta)\in(0,\frac{1}{2})$
with the following property. Let $r>0$ and let $u$ solve
$\Delta u=1-\chi_{\Lambda(u)}$ in a neighborhood of $\overline B_{2r}$.
Assume $H(r)>0$, $D(s)\geq2H(s)$ for $0<s\leq2r$, and
\begin{equation}\label{eq:pinch}
 N(2r)\leq2+\sigma,\qquad \eps(r)\leq\sigma.
\end{equation}
Then $\|J(r)\|_{L^2(\partial B_1)}\geq\frac{1}{2}\eps(r)$ and, for
every $\theta\in\partial B_1$ with $r\theta\in\Lambda$,
\begin{equation}\label{eq:dir}
 Y(\theta)\leq-\frac{1}{2n},\qquad
 \frac{|J(r)(\theta)|}{\|J(r)\|_{L^2(\partial B_1)}}\leq\delta ,
\end{equation}
where $Y$ is given by~\eqref{eq:Y}.
\end{lem}

\begin{proof}
If the lemma fails for some $\delta>0$, there are $\sigma_j\to0$
and counterexamples $(u_j,r_j)$ with $\sigma=\sigma_j$. Write
$w_j=u_j-p_*$ and use the subscript $j$ for the associated quantities.
The radii $r_j$ need not tend to zero.

\smallskip
\noindent \emph{Step 1. Comparison of the two scales.}
Since $H_j(2r_j)\geq H_j(r_j)>0$, we may normalize at $2r_j$.
Set
\[
 Z_j(x)=\frac{w_j(r_jx)}{h_j(2r_j)},\qquad
 F_j(s)=\frac{Z_j(s\,\cdot)}{s^2},\qquad 0<s\leq2.
\]
In this normalization the Weiss functional takes the form
\[
 \cW_j(s):=\frac{D_j(r_js)-2H_j(r_js)}{s^4 H_j(2r_j)}
 =\frac{r_j^4}{H_j(2r_j)}\,\frac{D_j(t)-2H_j(t)}{t^4},
 \qquad t=r_js.
\]
By assumption, $\cW_j\geq0$ and
$\cW_j(2)=\frac{N_j(2r_j)-2}{16}\leq\frac{\sigma_j}{16}$.
The Weiss identity in the proof of Lemma~\ref{lem:freq} uses only
\eqref{eq:HD}. Since $s\partial_s=t\partial_t$, it gives, for almost
every $s\in(0,2)$,
\[
 s\cW_j'(s)
 =2\left\|\frac{t\partial_\nu w_j(t\,\cdot)-2w_j(t\,\cdot)}
                   {s^2 h_j(2r_j)}\right\|_{L^2(\partial B_1)}^2
 =2\|sF_j'(s)\|_{L^2(\partial B_1)}^2 .
\]
Integrating over $[a,2]$ for any $0<a<2$ and applying Cauchy--Schwarz
between $1$ and $s$, we obtain
\[
 \begin{aligned}
 \int_a^2\|sF_j'(s)\|_{L^2(\partial B_1)}^2\frac{\dd s}{s}
 &\leq\frac{\sigma_j}{32},\\
 \|F_j(s)-F_j(1)\|_{L^2(\partial B_1)}
 &\leq\left(\frac{\sigma_j|\log s|}{32}\right)^{\frac{1}{2}}
 \quad(0<s\leq2).
 \end{aligned}
\]
Since $\|F_j(2)\|_{L^2(\partial B_1)}=\frac{1}{4}$, it follows that
\[
 c_j:=\frac{h_j(r_j)}{h_j(2r_j)}=\|F_j(1)\|_{L^2(\partial B_1)}
 \longrightarrow\frac{1}{4}.
\]

\smallskip
\noindent \emph{Step 2. Identification of the limit.}
Set $v_j=\frac{Z_j}{c_j}$, $b_j=\eps_j(r_j)$ and
$K_j=r_j^{-1}\Lambda(u_j)$. Then $0<b_j\leq\sigma_j$ and
$\|v_j\|_{L^2(\partial B_1)}=1$. Monotonicity of $H_j$ and the
definition of $N_j$ give
\[
 \int_{B_2}Z_j^2\dd x\leq\frac{2^n}{n},\qquad
 \int_{B_2}|\nabla Z_j|^2\dd x=2^{n-2}N_j(2r_j).
\]
Thus $v_j$ is bounded in $H^1(B_2)$. As in Section~\ref{sec:compact},
the absolute values of its tangential derivatives are subharmonic.
Lemma~\ref{lem:anisotropic} gives local equicontinuity, so a
subsequence converges locally uniformly in $B_2$ to a function
$q$ with $\|q\|_{L^2(\partial B_1)}=1$.

For each $0<s<2$, we have $F_j(s)=c_j\frac{v_j(s\,\cdot)}{s^2}$.
The comparison of scales therefore yields
\[
 0=\lim_{j\to\infty}\|F_j(s)-F_j(1)\|_{L^2(\partial B_1)}
 =\frac{1}{4}\left\|\frac{q(s\,\cdot)}{s^2}-q\right\|_{L^2(\partial B_1)}.
\]
By continuity, $q(s\theta)=s^2q(\theta)$ for all $\theta\in\partial B_1$.

Since $\frac{u_j(r_jx)}{r_j^2}=p_*(x)+b_jv_j(x)$, we may apply
Lemma~\ref{lem:contact} on interior balls. A finite covering of
each compact $K\subset B_2$ gives, uniformly for $x\in K_j\cap K$,
\[
 |x_n|\leq C_K b_j^{\frac{n+1}{2n+1}},\qquad
 |v_j(x)|\leq C_K b_j^{\frac{1}{2n+1}}.
\]
The first estimate locates the support of the limiting measure.
Indeed,
\[
 \mu_j:=-\Delta v_j=\frac{1}{b_j}\chi_{K_j}\dd x
 \longrightarrow -\Delta q\quad\text{in distributions},
\]
and $K_j$ eventually misses every compact subset of $B_2\setminus L$.
Thus $-\Delta q$ is a nonnegative measure supported on $L$.
Lemma~\ref{lem:degree2} gives $q\in\cQ$. In particular, testing
against a nonnegative $\zeta\in C_c^\infty(B_2)$ equal to one on
$\overline B_1$ yields
\[
 0\leq\mu_j(\overline B_1)\leq\int\zeta\dd\mu_j
 =-\int v_j\Delta\zeta\dd x\longrightarrow0.
\]

\smallskip
\noindent \emph{Step 3. Control of the modified moment.}
Since $\Pi q=q$ and~\eqref{eq:ballmoment} holds at every radius,
\begin{equation}\label{eq:projalign}
 \frac{M_j(r_j)}{b_j}=\Pi(v_j|_{\partial B_1})\longrightarrow q,\qquad
 \frac{\ip{\dot M_j(r_j)}{P}}{b_j}
    =-\int_{B_1}P\dd\mu_j\longrightarrow0\quad(P\in\cQ).
\end{equation}
By finite dimensionality, $\frac{\dot M_j(r_j)}{b_j}\to0$ and
$\frac{J_j(r_j)}{b_j}\to q$ uniformly on $\partial B_1$.
Since $v_j\to q$ uniformly there as well,
\begin{equation}\label{eq:alignment}
 \frac{\|J_j(r_j)\|_{L^2(\partial B_1)}}{b_j}\longrightarrow1,\qquad
 \left\|\frac{J_j(r_j)}{b_j}-v_j\right\|_{C^0(\partial B_1)}
       \longrightarrow0.
\end{equation}
For large $j$, the first limit gives
$\|J_j(r_j)\|_{L^2(\partial B_1)}\geq\frac{1}{2}b_j$.
Taking $K=\partial B_1$ in the estimates above gives, for every
$\theta\in K_j\cap\partial B_1$,
\[
 \begin{aligned}
 Y(\theta)&\leq-\frac{1}{n}+C b_j^{\frac{2(n+1)}{2n+1}},\\
 \frac{|J_j(r_j)(\theta)|}{\|J_j(r_j)\|_{L^2(\partial B_1)}}
 &\leq 2\left(\left\|\frac{J_j(r_j)}{b_j}-v_j\right\|_{C^0(\partial B_1)}
             +C b_j^{\frac{1}{2n+1}}\right).
 \end{aligned}
\]
By~\eqref{eq:alignment}, this gives~\eqref{eq:dir} uniformly in
$\theta$ for large $j$, a contradiction.
\end{proof}

\begin{rem}
Lemma~\ref{lem:onescale} holds even when $J(0+)\ne0$. For example,
let $P(x)=x_1^2-x_n^2$ and $u=p_*+\tau P$ with $0<\tau<\frac{1}{2}$.
The origin is a rank-two singular point. Since
$\Lambda(u)=\{x_1=x_n=0\}$ has measure zero and $\Delta u=1$,
$u$ solves~\eqref{eq:problem}. Here $N\equiv2$,
$\eps\equiv\tau\|P\|_{L^2(\partial B_1)}$ and $J\equiv\tau P$,
so the hypotheses hold for sufficiently small $\tau$.
\end{rem}

With these preparations, we now turn to the proof of Theorem~\ref{thm:gap}.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Return to a point of the top stratum, with coordinates as in
Section~\ref{sec:compact}. Set
\[
 \delta=\frac{1}{4n\|Y\|_{L^2(\partial B_1)}},\qquad
 \alpha_0=\sigma(n,\delta),
\]
where $\sigma$ is given by Lemma~\ref{lem:onescale}. Both constants
depend only on $n$.

Suppose $\lambda_*<2+\alpha_0$. By Lemma~\ref{lem:freq}, $H>0$,
$D\geq2H$ and $\eps(r)\to0$. Choose $R>0$ so small that
$\overline B_{2R}$ lies in the domain, $N(2R)<2+\alpha_0$ and
$\eps(R)\leq\alpha_0$. By monotonicity of $N$ and $\eps$,
Lemma~\ref{lem:onescale} applies at every $0<r\leq R$.
In particular, $J(r)\ne0$ throughout this interval.

To compare $\|J(r)\|_{L^2(\partial B_1)}$ with $\ip{J(r)}{Y}$, set
$m(r)=\int_{\partial B_1}\chi_\Lambda(r\theta)\dd\sigma(\theta)$.
Since the exceptional set in~\eqref{eq:shellmoment} is independent
of $P$, we may test the identity against both
$\frac{J(r)}{\|J(r)\|_{L^2(\partial B_1)}}$ and $Y$.
The chain rule and~\eqref{eq:dir} give, for almost every $0<r<R$,
\begin{align}
 \left|r\frac{\dd}{\dd r}\|J(r)\|_{L^2(\partial B_1)}\right|
 &=\left|\left\langle \dot J(r),\frac{J(r)}{\|J(r)\|_{L^2(\partial B_1)}}\right\rangle\right|
 \leq\frac{\delta}{n+2}\,m(r), \label{eq:normder}\\
 \ip{\dot J(r)}{Y}&\geq \frac{1}{2n(n+2)}\,m(r). \label{eq:component}
\end{align}
For $0<\rho<R$, both $J$ and its norm are absolutely continuous
on $[\rho,R]$. Combining~\eqref{eq:normder} and~\eqref{eq:component}
and integrating with respect to $\frac{\dd r}{r}$ gives
\[
 \|J(R)\|_{L^2(\partial B_1)}-\|J(\rho)\|_{L^2(\partial B_1)}
 \leq 2n\delta\,\ip{J(R)-J(\rho)}{Y}.
\]
Now $J(\rho)\to0$ by Lemma~\ref{lem:moments}. Letting $\rho\to0$
and applying Cauchy--Schwarz, we obtain
\[
 \begin{aligned}
 0<\|J(R)\|_{L^2(\partial B_1)}&\leq2n\delta\,\ip{J(R)}{Y}\\
 &\leq2n\delta\,\|Y\|_{L^2(\partial B_1)}\,\|J(R)\|_{L^2(\partial B_1)}
 =\frac{1}{2}\|J(R)\|_{L^2(\partial B_1)}.
 \end{aligned}
\]
This contradiction proves~\eqref{eq:gap}.
\end{proof}

\vspace{3mm}

\section{Blow-ups on the thin space}\label{sec:limits}

Set $\kappa=2+\alpha_0$ and suppose $0\in\anom$. By Lemma~\ref{lem:freq},
every sequence $r_j\to0$ satisfies~\eqref{eq:convassump} with
$R_0=\infty$ and $\lambda=\lambda_*$. Hence every second blow-up
is $\lambda_*$-homogeneous by Proposition~\ref{prop:compact}.
Theorem~\ref{thm:gap} and the definition of $\anom$ give
\begin{equation}\label{eq:degreeinterval}
 \kappa\leq\lambda_*<\frac{5}{2}.
\end{equation}

\subsection{The domain variation identity}
For frequency formulas and the structure of the singular set in the
thin obstacle problem, see Garofalo and Petrosyan~\cite{GP}, Focardi
and Spadaro~\cite{FoSp} and the survey by Fern\'andez-Real~\cite{FRsurvey}.
Here we derive a frequency formula at every point of $L$ from a
domain variation identity preserved under further blow-ups.

Let $\mathcal F$ consist of all nonzero $q\in H^1_{\loc}(\R^n)\cap C^0(\R^n)$
with the following properties.
\begin{enumerate}[(i)]
\item $q$ is even in $x_n$ and $-\Delta q$ is a nonnegative Radon
measure supported on $L\cap\{q=0\}$.
\item $|\partial_\tau q|$ is subharmonic in the sense of distributions
for every unit vector $\tau\in L$.
\item For every $z\in L$ and $\phi\in C_c^\infty(\R^n)$, the vector
field $X(x)=\phi(x)(x-z)$ satisfies
\begin{equation}\label{eq:stationary}
 \int_{\R^n}
 \left(|\nabla q|^2\dvg X-2\nabla q\cdot DX\nabla q\right)\dd x=0 .
\end{equation}
\end{enumerate}
Homogeneity is not required. A change of variables shows that
$c\,q(z+s\,\cdot)\in\mathcal F$ for $q\in\mathcal F$, $z\in L$
and $c,s>0$.

\begin{lem}\label{lem:class}
Every second blow-up at an anomalous point belongs to $\mathcal F$.
\end{lem}

\begin{proof}
Let $v_j\to q$ as in Proposition~\ref{prop:compact}. This gives
\textup{(ii)} and the assertion about $-\Delta q$ in \textup{(i)}.
Reflection $\mathcal R$ across $L$ leaves the measure $\Delta q$
invariant, so $q-q\circ\mathcal R$ is harmonic in $\R^n$.
Since $\lambda_*$ is nonintegral by~\eqref{eq:degreeinterval},
analyticity at the origin forces this $\lambda_*$-homogeneous
function to vanish.

To prove \textup{(iii)}, fix $z\in L$ and $X(x)=\phi(x)(x-z)$.
For large $j$, the domain of $v_j$ contains $\supp\phi$.
On $K_j$ we have $v_j=-\frac{x_n^2}{2b_j}$ and
$\nabla v_j=-\frac{x_n}{b_j}e_n$, hence
$(x-z)\cdot\nabla v_j=2v_j$ there. Since $\Delta v_j$ vanishes
off $K_j$, integration by parts gives
\begin{align*}
 \int \big(|\nabla v_j|^2\dvg X-2\nabla v_j\cdot DX\nabla v_j\big)\dd x
 &=2\int (X\cdot\nabla v_j)\Delta v_j\dd x\\
 &=4\int\phi v_j\Delta v_j\dd x .
\end{align*}
By Proposition~\ref{prop:compact}, $v_j\Delta v_j\to0$ locally in
total variation and $v_j\to q$ strongly in $H^1_{\loc}$. Passing to
the limit proves~\eqref{eq:stationary}.
\end{proof}

For $q\in\mathcal F$ and $z\in L$, set
\[
 H_z(r)=\int_{\partial B_1} q(z+r\theta)^2\dd\sigma(\theta),\qquad
 D_z(r)=r^{2-n}\int_{B_r(z)}|\nabla q|^2\dd x,\qquad
 N_z(r)=\frac{D_z(r)}{H_z(r)} .
\]
We also write $N_{q,z}$ to indicate the dependence on $q$.

\begin{lem}\label{lem:thinfrequency}
Let $q\in\mathcal F$ and $z\in L$. Then $H_z(r)>0$ for every $r>0$
and $N_z$ is nondecreasing. More precisely,
\begin{equation}\label{eq:thinfrequency}
 \frac{\dot H_z}{2H_z}=N_z,\qquad
 \frac{\dot N_z}{2}
 =\frac{\left\|r\partial_r q(z+r\,\cdot)-N_z(r)q(z+r\,\cdot)\right\|_{L^2(\partial B_1)}^2}{H_z(r)}
\end{equation}
for almost every $r>0$. If $q$ is homogeneous of degree $\lambda$
about the origin, then $N_z(\infty)=\lambda$.
\end{lem}

\begin{proof}
Since $q\Delta q=0$ by \textup{(i)}, \eqref{eq:measure} gives
$\Delta(q^2)=2|\nabla q|^2$ in distributions. If $H_z(r)=0$, the
maximum principle gives $q=0$ in $B_r(z)$. This ball meets both
half-spaces, so unique continuation in each and continuity across
$L$ would give $q\equiv0$.

Write $\rho=|x-z|$ and take $\phi(x)=\zeta(\rho)$
in~\eqref{eq:stationary}, with $\zeta$ constant near zero. Then
\[
 (n-2)\int\zeta(\rho)|\nabla q|^2\dd x+
 \int\rho\zeta'(\rho)\big(|\nabla q|^2-2|\partial_\rho q|^2\big)\dd x=0.
\]
Testing the equation for $q^2$ gives
$\int\phi|\nabla q|^2\dd x=-\int q\nabla q\cdot\nabla\phi\dd x$.
By smooth approximation, we may take $\zeta$ in both identities
to be one on $[0,r]$, linear on $[r,r+h]$ and zero beyond $r+h$.
Letting $h\to0$ and applying Lebesgue differentiation in $\rho$,
we obtain for almost every $r>0$
\begin{align*}
 (n-2)\int_{B_r(z)}|\nabla q|^2\dd x
   &=r\int_{\partial B_r(z)}(|\nabla q|^2-2|\partial_\nu q|^2)\dd\sigma,\\
 \int_{B_r(z)}|\nabla q|^2\dd x
   &=\int_{\partial B_r(z)}q\,\partial_\nu q\dd\sigma .
\end{align*}
Polar integration and Sobolev slicing on annuli give local absolute
continuity of $D_z$ and $H_z$, respectively. The identities above yield
\[
 \dot D_z=2\|r\partial_r q(z+r\,\cdot)\|_{L^2(\partial B_1)}^2,
 \qquad \dot H_z=2D_z .
\]
Formula~\eqref{eq:thinfrequency} follows by differentiating $N_z$
and completing the square.

If $q$ is $\lambda$-homogeneous, then $H_0(r)=r^{2\lambda}H_0(1)$
and $N_0\equiv\lambda$. Scaling gives
$N_z(R)=N_{q,\frac{z}{R}}(1)\to N_0(1)$ as $R\to\infty$ by continuity
of $q$ and local integrability of $|\nabla q|^2$.
\end{proof}

\subsection{Accumulation of top-stratum points}
To track top-stratum points under rescaling, define
\[
 T(q)=\{z\in L:N_{q,z}(0+)\geq\kappa\},\qquad q\in\mathcal F.
\]
The next lemma uses the even part of the remainder after a change
of center, following~\cite[Lemma~3.3]{FS} and~\cite[Lemma~3.7]{JS}.

\begin{lem}\label{lem:transfer}
Suppose $0\in\anom$ and $v_{r_j}\to q$ as in
Proposition~\ref{prop:compact}, with $r_j\to0$.
If $a_j\in\topset$ and $z_j=\frac{a_j}{r_j}\to z$, then $z\in T(q)$.
\end{lem}

\begin{proof}
Since $z_j\in K_{r_j}$, Lemma~\ref{lem:contact} gives $z\in L$.
To compare the remainders at $0$ and $a_j$, set $b_j=\eps(r_j)$ and
\begin{align*}
 P_j(y)&=\frac{p_*(z_j+y)-p_{*,a_j}(y)}{b_j},\\
 F_j(y)&=v_{r_j}(z_j+y)+P_j(y)
     =\frac{u(a_j+r_j y)-r_j^2p_{*,a_j}(y)}{h(r_j)} .
\end{align*}
By Theorem~\ref{thm:gap} and Lemma~\ref{lem:freq} at $a_j$, for all
sufficiently large $j$ we have
\begin{equation}\label{eq:translatebound}
 \left\|F_j(s\,\cdot)\right\|_{L^2(\partial B_1)}\leq s^\kappa\|F_j\|_{L^2(\partial B_1)}
 \qquad(0<s<1).
\end{equation}

Since both quadratics have Laplacian one, $P_j$ is harmonic of
degree at most two. Its homogeneous components are orthogonal on
$\partial B_1$, so for $0<s<1$,
\[
 s^2\|P_j\|_{L^2(\partial B_1)}
 \leq\|P_j(s\,\cdot)\|_{L^2(\partial B_1)}
 \leq s^\kappa\|P_j\|_{L^2(\partial B_1)}+C,
\]
where the second inequality uses~\eqref{eq:translatebound} and the
local uniform bound on $v_{r_j}$. Since $\kappa>2$, taking
$s=\frac{1}{2}$ bounds $\|P_j\|_{L^2(\partial B_1)}$ and hence all
coefficients of $P_j$.

Write $\nu_{a_j}=(\nu'_j,\nu_{j,n})$. By~\eqref{eq:rankone},
\[
 2b_jP_j(y)=(z_{j,n}+y_n)^2-(\nu'_j\cdot y'+\nu_{j,n}y_n)^2 .
\]
Comparing the coefficients of $y_n$, $y_n^2$ and $y_iy_n$ for $i<n$
gives
\[
 z_{j,n}=O(b_j),\qquad 1-\nu_{j,n}^2=O(b_j),\qquad
 \nu_{j,n}\nu'_j=O(b_j).
\]
Since $|\nu_{j,n}|\to1$, we have $|\nu'_j|=O(b_j)$ and hence
$1-\nu_{j,n}^2=|\nu'_j|^2=O(b_j^2)$. Thus the part of $P_j$ even
in $y_n$ tends to zero locally uniformly.

Since $z\in L$, the function $q(z+\,\cdot)$ is even in $y_n$.
Thus the even parts of $F_j$ converge locally uniformly to
$q(z+\,\cdot)$. By orthogonality of the even and odd parts,
\eqref{eq:translatebound} and the uniform bound on
$\|F_j\|_{L^2(\partial B_1)}$, we obtain
\[
 H_z(s)\leq\liminf_{j\to\infty}\|F_j(s\,\cdot)\|_{L^2(\partial B_1)}^2
 \leq C s^{2\kappa}\qquad(0<s<1).
\]
If $N_z(0+)<\gamma<\kappa$, choose $s_0\in(0,1)$ with $N_z(s_0)<\gamma$.
By monotonicity and~\eqref{eq:thinfrequency},
$H_z(s)\geq H_z(s_0)(\frac{s}{s_0})^{2\gamma}$ for $0<s<s_0$.
This contradicts the upper bound as $s\to0$, proving $z\in T(q)$.
\end{proof}

\subsection{Further blow-ups}
The next lemma describes how $T(q)$ and the translation symmetries
of $q$ behave under further blow-ups.

\begin{lem}\label{lem:iteration}
Let $q\in\mathcal F$ be $\lambda$-homogeneous, with
$\kappa\leq\lambda<\frac{5}{2}$. Let $z\in T(q)$ and $s_j\to0$.
Then a subsequence of
\[
 Q_j(y)=\frac{q(z+s_jy)}{\sqrt{H_z(s_j)}}
\]
converges locally uniformly and strongly in $H^1_{\loc}(\R^n)$ to a
function $Q\in\mathcal F$ homogeneous of degree
$\beta=N_{q,z}(0+)\in[\kappa,\lambda]$. Along this subsequence the
following hold.
\begin{enumerate}[(i)]
\item If $z+s_jy_j\in T(q)$ and $y_j\to y$, then $y\in T(Q)$.
\item If $q$ is invariant under translations along a subspace
$V\subset L$, then $Q$ is invariant under translations along
$V+\R z$.
\end{enumerate}
\end{lem}

\begin{proof}
Since $z\in T(q)$, Lemma~\ref{lem:thinfrequency} gives
$\kappa\leq\beta\leq N_{q,z}(\infty)=\lambda$.
Integrating the height identity in~\eqref{eq:thinfrequency} and
rescaling the energy, we obtain for each $R>0$
\[
 \begin{aligned}
 \|Q_j(R\,\cdot)\|_{L^2(\partial B_1)}^2&=\frac{H_z(s_jR)}{H_z(s_j)}
        \longrightarrow R^{2\beta},\\
 \int_{B_R}|\nabla Q_j|^2\dd y&=
 R^{n-2} N_{q,z}(s_jR)\|Q_j(R\,\cdot)\|_{L^2(\partial B_1)}^2 .
 \end{aligned}
\]
Since $H_z$ is nondecreasing, $Q_j$ is locally bounded in $H^1$.
Each $Q_j$ belongs to $\mathcal F$, so Lemma~\ref{lem:anisotropic}
gives local equicontinuity. Along a subsequence, $Q_j\to Q$ locally
uniformly and weakly in $H^1_{\loc}$, with $\|Q\|_{L^2(\partial B_1)}=1$.

The limit $Q$ is even in $y_n$, and $-\Delta Q$ is a nonnegative
measure as the distributional limit of $-\Delta Q_j$. Local uniform
convergence implies that every limit of points in $L\cap\{Q_j=0\}$
lies in $L\cap\{Q=0\}$. Hence $\supp(-\Delta Q)\subset L\cap\{Q=0\}$.
Since $Q_j\Delta Q_j=Q\Delta Q=0$, the energy identity~\eqref{eq:measure}
gives strong $H^1_{\loc}$ convergence as in Proposition~\ref{prop:compact}.
Thus $|\partial_\tau Q_j|\to|\partial_\tau Q|$ in $L^2_{\loc}$.
Both subharmonicity and~\eqref{eq:stationary} pass to the limit,
so $Q\in\mathcal F$.

We next pass to the limit in the frequency at moving centers.
For $y_j\in L$ with $y_j\to y$ and $R>0$,
\[
 N_{Q,y}(R)=\lim_{j\to\infty}N_{Q_j,y_j}(R)
   =\lim_{j\to\infty}N_{q,z+s_jy_j}(s_jR).
\]
Indeed, $Q_j(y_j+R\,\cdot)\to Q(y+R\,\cdot)$ uniformly on $\partial B_1$,
and the limiting height is positive. The energies converge since
$|\nabla Q_j|^2\to|\nabla Q|^2$ in $L^1_{\loc}$ and
$\chi_{B_R(y_j)}\to\chi_{B_R(y)}$ almost everywhere.

Taking $y_j=0$ gives $N_{Q,0}\equiv\beta$. Hence~\eqref{eq:thinfrequency}
yields $y\cdot\nabla Q=\beta Q$ almost everywhere, so $Q$ is
$\beta$-homogeneous by integration along rays and continuity.
If $z+s_jy_j\in T(q)$, then $y_j\in L$ and monotonicity gives
$N_{q,z+s_jy_j}(s_jR)\geq\kappa$. Thus $N_{Q,y}(R)\geq\kappa$ for
every $R>0$, proving \textup{(i)}.

Finally, each $Q_j$ inherits the translation invariance of $q$ along
$V$. Homogeneity of $q$ at the origin gives
\[
 z\cdot\nabla Q_j(y)=s_j\big(\lambda Q_j(y)-y\cdot\nabla Q_j(y)\big)
      \longrightarrow0\quad\text{in }L^2_{\loc}(\R^n).
\]
Thus $z\cdot\nabla Q=0$ in distributions. By continuity, $Q$ is
invariant under translations along $V+\R z$, proving \textup{(ii)}.
\end{proof}

\vspace{3mm}

\section{Structure of the top stratum}\label{sec:geometry}

\subsection{Reduction to two variables}
The planar reduction below requires no sign condition on $q|_L$.
Compare~\cite[Appendix~A]{FoSp} and~\cite[Lemma~3.3]{JS}.

\begin{lem}\label{lem:planar}
Let $q\in\mathcal F$ be homogeneous of degree $\beta>0$.
If $q$ is invariant under translations along an $(n-2)$-dimensional
subspace of $L$, then $\beta\in\frac{1}{2}\mathbb N$.
\end{lem}

\begin{proof}
By translation invariance along the given subspace $V$, we may
regard $q$ as a function on the plane $V^\perp$ with horizontal
axis $L\cap V^\perp$. It is even across this axis and, since
$\supp\Delta q\subset L\cap\{q=0\}$, harmonic except possibly at
its zeros on the axis. In the upper half-plane, write
$q(r,\theta)=r^\beta f(\theta)$. Then
\[
 f''+\beta^2 f=0,\qquad
 f(\theta)=A\cos(\beta\theta)+B\sin(\beta\theta).
\]
At each endpoint of $[0,\pi]$, either $f=0$ or $f'=0$. Indeed, if
$f\ne0$, harmonicity and evenness across the corresponding ray give
$f'=0$. Since $(A,B)\ne(0,0)$, identical endpoint conditions give
$\sin(\pi\beta)=0$ and mixed conditions give $\cos(\pi\beta)=0$.
Thus $\beta\in\frac{1}{2}\mathbb N$.
\end{proof}

\begin{cor}\label{cor:low}
For $n=2$, $\Sigma_{1,a}=\varnothing$.
For $n=3$, every point of $\Sigma_{2,a}$ is isolated in~$\Sigma_2$.
\end{cor}

\begin{proof}
By Lemma~\ref{lem:class} and~\eqref{eq:degreeinterval}, any second
blow-up at an anomalous point belongs to $\mathcal F$ and has degree
in $[\kappa,\frac{5}{2})$. Since $\kappa>2$, this interval contains
no multiple of $\frac{1}{2}$. For $n=2$, Lemma~\ref{lem:planar}
with $V=\{0\}$ therefore excludes anomalous points.

For $n=3$, suppose that $a_j\in\Sigma_2\setminus\{0\}$ converge to
$0\in\Sigma_{2,a}$. Set $r_j=|a_j|$. Passing to a subsequence, we
have $\frac{a_j}{r_j}\to z\in\partial B_1$ and $v_{r_j}\to q$.
Lemma~\ref{lem:transfer} gives $z\in T(q)$. By Lemma~\ref{lem:iteration},
a blow-up of $q$ at $z$ is invariant along $\R z$ and still has degree
in $[\kappa,\frac{5}{2})$, contradicting Lemma~\ref{lem:planar}.
\end{proof}

\vspace{2mm}

\subsection{The Hausdorff dimension of the anomalous set}
Fern\'andez-Real and Torres-Latorre~\cite{FTL} used dimension reduction
to study anomalous quadratic points in monotone families of solutions
to the thin obstacle problem. Here we apply the method to a fixed
solution of~\eqref{eq:problem}.

For $s>0$, define the $s$-dimensional Hausdorff content by
\[
 \Hcon(E)=\inf\left\{\sum_i \rho_i^s:
                   E\subset\bigcup_i B_{\rho_i}(x_i)\right\},
\]
where the covers are countable. The next lemma gives a limiting set
of positive content. See also~\cite[Lemma~3.5]{FS}.

\begin{lem}\label{lem:content}
Let $E\subset\R^n$ be bounded and suppose $\Hcon(E)>0$ for some $s>0$.
Then there exist $x\in E$, radii $r_j\to0$ and a compact set
$A\subset\overline B_1$ with $\Hcon(A)>0$ such that
\[
 A_j=\overline{\left(\frac{E-x}{r_j}\right)\cap B_1}
       \longrightarrow A
\]
in the Hausdorff metric. For each $y\in A$, there are $x_j\in E$
such that $\frac{x_j-x}{r_j}\to y$ along the same sequence.
\end{lem}

\begin{proof}
Set $c=2^{-s-2}$ and, for $m\geq1$, let
\[
 E_m=\left\{x\in E:\Hcon(E\cap B_r(x))<cr^s
                  \text{ for all }0<r<\frac{1}{m}\right\}.
\]
We claim that $\Hcon(E_m)=0$. Since $E_m$ is bounded, cover it by
finitely many balls centered in $E_m$ with radii less than $\frac{1}{m}$.
For each such ball $B_r(x)$, cover $E_m\cap B_r(x)$ by balls of radii
$\rho_i$ with $\sum_i\rho_i^s<cr^s$. Discard any ball disjoint from
$E_m\cap B_r(x)$. Recenter each remaining ball at a point of its
intersection with $E_m\cap B_r(x)$ and double its radius. These balls
still cover $E_m\cap B_r(x)$, and
$\sum_i(2\rho_i)^s<2^s c r^s=\frac{1}{4}r^s$.
Each new radius is smaller than $r$, so we can iterate. The sum of
the $s$-th powers of the radii tends to zero, proving the claim.

By countable subadditivity, some $x\in E$ lies outside every $E_m$.
Choose $r_j\to0$ with $\Hcon(E\cap B_{r_j}(x))\geq cr_j^s$.
Then $\Hcon(A_j)\geq c$ by scaling. By compactness in the Hausdorff
metric, a subsequence converges to a compact set $A\subset\overline B_1$.
Any open ball cover of $A$ has a finite subcover that covers $A_j$
for all large $j$, so $\Hcon(A)\geq c$. For $y\in A$, choose
$y_j\in A_j$ tending to $y$ and then $x_j\in E$ with
$\left|\frac{x_j-x}{r_j}-y_j\right|<\frac{1}{j}$.
\end{proof}

\begin{prop}\label{prop:dimension}
If $n\geq4$, then $\Hdim(\anom)\leq n-3$.
\end{prop}

\begin{proof}
Suppose $n-3<s<\Hdim(\anom)$. Then $\Hcon(\anom)>0$, since zero
content would give covers with both $\sum_i\rho_i^s$ and
$\sup_i\rho_i$ arbitrarily small. Apply Lemma~\ref{lem:content}
to $\anom$ and choose coordinates with $x=0$ and $\nu_0=e_n$.
Pass to a further subsequence so that $v_{r_j}\to q$.
Each $y\in A$ is a limit of rescaled anomalous points along this
same subsequence. Hence $A\subset T(q)$ by Lemma~\ref{lem:transfer},
and in particular
\begin{equation}\label{eq:positive}
 \Hcon(T(q)\cap\overline B_1)>0 .
\end{equation}

By Lemma~\ref{lem:class} and~\eqref{eq:degreeinterval}, $q\in\mathcal F$
has degree in $[\kappa,\frac{5}{2})$. Let $V\subset L$ be a subspace
along which $q$ is invariant. Start with $V=\{0\}$. If
$\dim V\leq n-3<s$, then
$\Hcon(V\cap\overline B_1)=0$. Thus $(T(q)\cap\overline B_1)\setminus V$
has positive $s$-content. Apply Lemma~\ref{lem:content} to this set
to obtain $z\in T(q)\setminus V$ and scales $s_j\to0$.

Take a blow-up $Q$ at $z$ along a subsequence of these scales.
By part \textup{(i)} of Lemma~\ref{lem:iteration}, the new limiting set
lies in $T(Q)$, so $Q$ satisfies~\eqref{eq:positive}. Its degree remains
in $[\kappa,\frac{5}{2})$. By part \textup{(ii)}, $Q$ is invariant
along $V+\R z$, of dimension $\dim V+1$. We can therefore iterate
with $(Q,V+\R z)$ in place of $(q,V)$. After $n-2$ steps,
Lemma~\ref{lem:planar} forces the degree to be a multiple of
$\frac{1}{2}$, a contradiction.
\end{proof}

\subsection{The covering by a hypersurface}
We conclude with the Whitney extension argument
of~\cite[Lemma~2.11]{JS} and~\cite[Lemma~3.1]{FS}.

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
Corollary~\ref{cor:low} and Proposition~\ref{prop:dimension} prove
\conjpartref{conj:JS:b} and the stronger isolation result for $n=3$.
For $n=2$, the absence of anomalous points gives
$\laa\geq\frac{5}{2}$ on $\Sigma_1$. Together with
Theorem~\ref{thm:gap}, this yields $\laa\geq2+\gamma$ on $\topset$,
where $\gamma=\frac{1}{2}$ for $n=2$ and $\gamma=\alpha_0$ for $n\geq3$.

Fix a ball $B'\Subset B_1$ and choose $r_0>0$ with
$2r_0<\operatorname{dist}(B',\partial B_1)$. For $a\in\topset\cap B'$
and $0<r\leq r_0$, Lemma~\ref{lem:freq} gives
\[
 \left\|w_a(r\,\cdot)\right\|_{L^2(\partial B_1)}
 \leq\left(\frac{r}{r_0}\right)^{2+\gamma}
       \left\|w_a(r_0\,\cdot)\right\|_{L^2(\partial B_1)}
 \leq C r^{2+\gamma}.
\]
The last bound is uniform in $a$ by~\eqref{eq:rankone} and local
boundedness of $u$. With $P_a(x)=p_{*,a}(x-a)$, polar integration gives
\begin{equation}\label{eq:taylor}
 \|u-P_a\|_{L^2(B_r(a))}\leq C r^{\frac{n}{2}+2+\gamma}.
\end{equation}
For $a,b\in\topset\cap B'$ with $0<d=|a-b|<\frac{r_0}{2}$, we have
$B_d(a)\subset B_{2d}(b)$. Applying~\eqref{eq:taylor} at both centers
gives $\|P_a-P_b\|_{L^2(B_d(a))}\leq C d^{\frac{n}{2}+2+\gamma}$.
Rescaling by $x=a+dy$ and using equivalence of norms on polynomials
of degree at most two, we obtain
\begin{equation}\label{eq:whitney}
 |D^k(P_a-P_b)(a)|\leq C d^{2+\gamma-k},\qquad k=0,1,2 .
\end{equation}

Fix $a_0\in\overline{\topset}\cap B'$ and choose a ball $B\Subset B'$
centered at $a_0$ with diameter less than $\frac{r_0}{2}$.
Set $K=\overline{\topset\cap B}$. By~\eqref{eq:whitney} with $k=2$,
$A_a=D^2P_a$ extends continuously to $K$ and remains a rank-one
orthogonal projection. The formula
$P_a(x)=\frac{1}{2}(x-a)\cdot A_a(x-a)$ then extends the polynomials
to $K$, where~\eqref{eq:whitney} holds by continuity.

The Whitney extension theorem for $C^{2,\gamma}$ jets
(see~\cite{Feff} and~\cite[Lemma~2.10]{JS}) gives a function
$F\in C^{2,\gamma}(\R^n)$ with quadratic Taylor polynomial $P_a$
at every $a\in K$. Choose a unit vector $\nu$ in the range of
$A_{a_0}$ and set $G=\nu\cdot\nabla F$. Then
\[
 G|_K=0,\qquad \nabla G(a_0)=A_{a_0}\nu=\nu\ne0 .
\]
By the implicit function theorem, $\{G=0\}$ is a $C^{1,\gamma}$
hypersurface near $a_0$ containing all nearby points of $\topset$.
This proves~\conjpartref{conj:JS:c} for $n\geq3$ and, since $\gamma=\frac{1}{2}$
for $n=2$, also proves~\conjpartref{conj:JS:a}.
\end{proof}

\end{document}